\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\iso}{\mathrm{iso}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\End}{\operatorname{End}}
\title{Counting Rank-Two Attractors:\\
Subpolynomial Bounds and Conditional Finiteness}
\author{Christopher D. Long}
\date{4 January 2027}
\hypersetup{pdftitle={Counting Rank-Two Attractors: Subpolynomial Bounds and Conditional Finiteness},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
At a rank-two attractor the two extreme Hodge lines span a rational plane. Its integral lattice has charge discriminant $d$, the absolute pairing of a basis. For polarized integral variations of odd weight with one-dimensional extreme spaces, we bound the number of isolated rank-two points with $d\le X$ by $O_\varepsilon(X^\varepsilon)$. When every rational simple monodromy factor has level at least three, the bound holds outside positive-dimensional strict special subvarieties if the rank-two locus is proper. It applies on the entire mirror-quintic curve. We use an exterior-square Hodge class and the counting argument of our rank theorem. The symmetric cube over $Y(3)$ instead gives growth of order $X^{3/2}$.

For Calabi--Yau threefold families on algebraic curves over $\overline{\mathbb{Q}}$ with full $\mathrm{Sp}_4$ monodromy, we also give a conditional argument for finiteness. Assuming OpenAI's finite-precision comparison theorem, $d$ is polynomially bounded in the maximum of field degree and logarithmic height, and that maximum is polynomially bounded in $1+\log d$. We also exclude transcendental rank-two parameters under the same input.
\end{abstract}

\section{Rank-two points and their discriminant}\label{sec:intro}
Moore asked whether attractor threefolds are arithmetic~\cite[\S8.2]{Moore}. His weak conjectures concern rank two, where the whole plane $H^{3,0}\oplus H^{0,3}$ is rational~\cite[\S8.2, Remark~3]{Moore}. Candelas, de la Ossa, Elmi and van Straten found such points in a one-parameter family and suggested that in one parameter there should be only finitely many~\cite[pp.~14--15]{CdOEvS}. Our earlier paper~\cite{LongI} proves this for curves with full symplectic monodromy, conditionally on two comparison hypotheses~\cite[Theorem~4]{LongI}. At a \emph{fixed} charge discriminant, finiteness of the rank-two points that are isolated in the Hodge locus of their discriminant class is unconditional, by finiteness of Hodge loci of bounded norm~\cite[Theorem~1.1]{BGST}. It gives no information as the discriminant grows. This paper supplies the uniform statement as a counting theorem. We use the counting argument of our rank theorem~\cite{RT} for this purpose. Section~\ref{sec:bounds} separates two arithmetic estimates in rank four. They give a different route to the conditional curve conclusion of~\cite[Theorem~4 and Corollary~8]{LongI}. Neither estimate is used in the counting theorems.

\paragraph{Setting.}
Let $S$ be a smooth connected complex quasi-projective variety and $V$ a polarized integral variation of Hodge structure on $S$ of odd weight $w=2k+1\ge1$, modulo torsion, with $h^{w,0}=1$. The integral polarization $Q$ is alternating. Fix its sign so that $Q(Cx,x)>0$ for real $x\ne0$, where $C$ is the Weil operator. For $s\in S$ put
\[
 L_s=V_s^{w,0}\oplus V_s^{0,w},\qquad
 M_s=\bigoplus_{p\notin\{0,w\}}V_s^{p,w-p},\qquad
 \Gamma_s=V_{\Z,s}\cap L_s .
\]
For a family of Calabi--Yau threefolds with $V=H^3$ this is the setting of~\cite[\S8.1]{Moore} and~\cite[\S1]{LongI}. A nonzero element of $\Gamma_s$ is an integral attractor charge, and the rank of $\Gamma_s$ is $0$, $1$ or $2$. The \emph{rank-two locus} is
\[
 \mathcal R=\{s\in S:\rank\Gamma_s=2\}.
\]
For $s\in\mathcal R$ and a basis $e,f$ of $\Gamma_s$ the \emph{charge discriminant} is
\[
 d(s)=|Q(e,f)|\in\Z_{>0}.
\]
It is independent of the basis and nonzero since $L_s\perp M_s$ and $Q$ is nondegenerate. Lemma~\ref{lem:plucker} identifies $d(s)$ with the covolume of $\Gamma_s$ in the Hodge metric. With the central charge normalized by $|Z(\gamma)|^2=\tfrac12 Q(C\gamma,\gamma)$ at the attractor point, the central charges of $\Gamma_s$ form a lattice in $\C$ of covolume $d(s)/2$.

\paragraph{Exceptional sets.}
Write $\mathcal R^{\iso}$ for the set of points of $\mathcal R$ that are isolated in $\mathcal R$ for the ordinary topology. Write $E$ for the union of all positive-dimensional strict special subvarieties of $S$. Here special subvarieties are the irreducible components of the locus of Hodge tensors~\cite[\S1 and Definition~4.4]{BKU}, and strict means different from $S$. Let $H_S$ be the connected algebraic monodromy group of $V$. We say $V$ satisfies (L3) if each $\Q$-simple ideal of $\Lie H_S$ has a nonzero Hodge grade of absolute value at least three. This is level at least three in the sense of~\cite[Definitions~4.13 and~4.15]{BKU}. If $w\ge3$ and $H_S=\Sp(V_\Q,Q)$, (L3) holds, since $y\mapsto Q(\omega,y)\omega$ for $0\ne\omega\in V^{w,0}$ is a symplectic endomorphism of grade $w$.

\begin{theorem}[Isolated rank-two points]\label{th:iso}
For every $\varepsilon>0$,
\[
 \#\{s\in\mathcal R^{\iso}:d(s)\le X\}\ll_{V,\varepsilon}X^\varepsilon\qquad(X\ge1).
\]
\end{theorem}

\begin{theorem}[Outside special subvarieties]\label{th:L3}
Suppose $V$ satisfies \textup{(L3)} and $\mathcal R\ne S$. For every $\varepsilon>0$,
\[
 \#\{s\in\mathcal R\setminus E:d(s)\le X\}\ll_{V,\varepsilon}X^\varepsilon\qquad(X\ge1).
\]
\end{theorem}

If $\dim S=1$, a positive-dimensional strict subvariety does not exist, so $E=\emptyset$. For $w\ge3$ full symplectic monodromy forces $\mathcal R\ne S$. Indeed if $\mathcal R=S$, the continuous extreme plane in a marking takes only countably many values and so is constant locally. It is then monodromy invariant, contradicting irreducibility unless the ambient rank is two. In rank two with only the two extreme types, Griffiths transversality makes the period line constant. The integral monodromy then lies in a compact stabilizer and is finite, again a contradiction.

\begin{corollary}[One parameter]\label{cor:curve}
Let $S$ be a curve, $w\ge3$ and $H_S=\Sp(V_\Q,Q)$. Then $\#\{s\in\mathcal R:d(s)\le X\}\ll_{V,\varepsilon}X^\varepsilon$. This applies to every integral variation underlying one of the fourteen hypergeometric families of Calabi--Yau threefolds with maximally unipotent monodromy at infinity, including the mirror quintic and the mirror bicubic.
\end{corollary}

For the hypergeometric groups, Zariski density in $\Sp_4$ follows from the criterion of Beukers and Heckman~\cite{BH}, as recorded by Brav and Thomas~\cite[p.~2 and table]{BT14}. The mirror bicubic has a rank-two point at a rational parameter by the splitting of Chen and Scheidegger~\cite[Theorem~5.13]{CS}, see~\cite[Theorem~18]{LongI}. In several variables Theorem~\ref{th:L3} applies to the families of~\cite[Theorem~4(2)]{LongI} and, for instance, to the double octic family of Lam and Tripathy with Zariski-dense $\Sp_{20}$ monodromy~\cite[Corollary~6]{LongI}.

\begin{proposition}[The level hypothesis is needed]\label{pr:sym3}
Let $V=\Sym^3R^1\pi_*\Z$ for the universal elliptic curve over $Y(3)$, with the polarization induced from the cup product. Then $V$ has weight three, $h^{3,0}=1$ and level one, and $\mathcal R$ is the set of CM points. A CM point whose elliptic curve has endomorphism ring of discriminant $D$ has
\[
 d=\frac{3|D|}{\gcd(3,D)} .
\]
In particular $\mathcal R$ is dense, $\mathcal R^{\iso}=E=\emptyset$, and $\#\{s\in\mathcal R:d(s)\le X\}\asymp X^{3/2}$.
\end{proposition}

Thus (L3) cannot be removed from Theorem~\ref{th:L3}, and isolation cannot be removed from Theorem~\ref{th:iso}. Section~\ref{sec:finite} explains why a subpolynomial bound is the natural unconditional statement, and how finiteness would follow from Galois orbits.

\paragraph{Relation to the rank theorem.}
Theorem~1 of~\cite{RT} counts isolated points of the extra Hodge tensor locus in a variation of even weight. The rank-two condition is not a Hodge condition on $V$, since $V$ has odd weight. It becomes one in $\bigwedge^2V$. The isolation that matters here is isolation in $\mathcal R$, which is weaker than isolation in the full tensor locus. Indeed $\mathcal R$ lies in that locus when $\mathcal R\ne S$, by Lemma~\ref{lem:local}, so isolated tensor points of $\mathcal R$ lie in $\mathcal R^{\iso}$. The new ingredient is that rational translates of the discriminant class remain decomposable. This lets the strict dimension inequality of~\cite[Proposition~5]{RT} be run inside $\mathcal R$. Theorem~\ref{th:L3} uses~\cite[Proposition~8]{RT} instead.

\section{The discriminant class}\label{sec:class}
Put $W=\bigwedge^2V$, a polarized integral variation of even weight $2w$ with the induced form
\[
 Q_2(a\wedge b,c\wedge d)=Q(a,c)Q(b,d)-Q(a,d)Q(b,c).
\]
It is the restriction of $Q\otimes Q$ on $V\otimes V$ up to a factor two, hence a polarization. Let $q=\pm Q_2$ with the sign making $q$ positive on real classes of type $(w,w)$, as in~\cite[\S1]{RT}.

\begin{lemma}\label{lem:plucker}
Let $s\in S$.
\begin{enumerate}
\item[(a)] If $s\in\mathcal R$ and $e,f$ is a basis of $\Gamma_s$, then $w_s=e\wedge f$ is an indivisible integral class of type $(w,w)$ in $W_s$, determined by the plane up to sign, and $q(w_s)=d(s)^2$.
\item[(b)] Let $a,b\in V_{\R,s}$ span a plane $P$ with $P_\C\cap M_s=0$. If $a\wedge b$ has type $(w,w)$ then $P_\C=L_s$. If moreover $a,b\in V_{\Q,s}$, then $s\in\mathcal R$ and $P$ is spanned by $\Gamma_s$.
\item[(c)] For $s\in\mathcal R$ the covolume of $\Gamma_s$ in the Hodge metric $Q(Cx,y)$ is $d(s)$. Its first minimum $\lambda_1$ satisfies $\lambda_1^2\le 2d(s)/\sqrt3$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The line $\bigwedge^2L_s=V^{w,0}_s\wedge V^{0,w}_s$ has type $(w,w)$ and contains $e\wedge f$. A saturated sublattice has a basis extending to a basis of $V_{\Z,s}$, so $e\wedge f$ is part of a basis of $\bigwedge^2V_{\Z,s}$. Finally $Q_2(e\wedge f,e\wedge f)=Q(e,e)Q(f,f)-Q(e,f)Q(f,e)=Q(e,f)^2$.

(b) The decomposition $W_s=\bigwedge^2L_s\oplus(L_s\wedge M_s)\oplus\bigwedge^2M_s$ is compatible with the Hodge decomposition. The middle summand is isomorphic to $L_s\otimes M_s$, whose types are $(w+p,q)$ and $(p,w+q)$ with $p+q=w$ and $p,q\ne 0$, so it has no component of type $(w,w)$. Write $a=a_L+a_M$ and $b=b_L+b_M$. The component of $a\wedge b$ in $L_s\otimes M_s$ is $a_L\otimes b_M-b_L\otimes a_M$, and it vanishes. Since $P_\C\cap M_s=0$, projection to $L_s$ is injective on $P$, so $a_L,b_L$ are independent and therefore $a_M=b_M=0$. Thus $P_\C=L_s$ by dimension. Rational $a,b$ then give $\rank\Gamma_s=2$ and $P=\Gamma_s\otimes\R$.

(c) On the real plane $L_{s,\R}$ the operator $C$ satisfies $C^2=-1$, so $\det C=1$. In the basis $e,f$ the Gram matrix of $Q(Cx,y)$ is $C^{\mathsf t}\Omega$ with $\Omega=\left(\begin{smallmatrix}0&\delta\\-\delta&0\end{smallmatrix}\right)$ and $\delta=Q(e,f)$, so its determinant is $\delta^2$. Hermite's inequality in dimension two gives the last claim. For the central charge write $\gamma=c\omega+\bar c\bar\omega$; then $Q(C\gamma,\gamma)=2|c|^2|Q(\omega,\bar\omega)|=2|Z(\gamma)|^2$ with $Z(\gamma)=Q(\gamma,\omega)/|Q(\omega,\bar\omega)|^{1/2}$.
\end{proof}

Fix $z\in\mathcal R$, a simply connected neighborhood $N$ of $z$ with a flat marking, and transport classes flatly within $N$. For $g\in GL(V_{\R,z})$ write $gw_z=ge\wedge gf$.

\begin{lemma}\label{lem:local}
There are neighborhoods $N'\subset N$ of $z$ and $\mathcal U$ of $1$ in $GL(V_{\R,z})$ such that whenever $s\in N'$, $g\in\mathcal U\cap GL(V_{\Q,z})$ and $gw_z$ is Hodge at $s$, the point $s$ lies in $\mathcal R$ with $\Gamma_s\otimes\Q=g(\Gamma_z\otimes\Q)$. In particular the Hodge locus of $w_z$ in $N'$ is contained in $\mathcal R$. If $\mathcal R\ne S$, then $w_z$ is new, that is, it does not remain Hodge on any neighborhood of $z$.
\end{lemma}
\begin{proof}
The condition $g(L_z)\cap M_s=0$ holds at $(1,z)$ since $L_z\cap M_z=0$, and it is open in $(g,s)$. Apply Lemma~\ref{lem:plucker}(b). For the last assertion, suppose $w_z$ remains Hodge near $z$. Its Hodge locus is a closed analytic subset of the universal cover with nonempty interior, hence everything, so by analytic continuation the plane $\Gamma_z\otimes\Q$ is flat and $\bigwedge^2$ of it is Hodge at every point. The Mumford--Tate group at each point preserves the line of $e\wedge f$, hence preserves the plane, so the plane is a sub-Hodge structure everywhere. The projector onto this nondegenerate flat plane preserves each Hodge summand. The trace of its restriction to each summand is a continuous integer and hence constant. Thus the plane is the extreme plane everywhere and $\mathcal R=S$.
\end{proof}

\section{The counting engine and proof of Theorem~\ref{th:iso}}\label{sec:proof}
We use the notation of~\cite[\S2]{RT}. Twist $W$ to weight zero. For $v\in W_{\Q,z}$ Hodge at $z$, let $Y\subset S$ be an irreducible algebraic subvariety of dimension $m>0$ through $z$ and $B$ a local branch at $z$. Let $H$ be the identity component of the Zariski closure of the monodromy of $Y^{\rm sm}$ on $V$, with $\mathfrak h=\Lie H_\C$ graded by Hodge type at $F_0=F(z)$. It acts on $W$ through $\bigwedge^2$. The isogeny from $H$ to its image in $GL(W)$ does not change $\mathfrak h$ or its grading, so the codimension
\[
 c(v)=\sum_{j<0}\dim_\C(\mathfrak h^jv)
\]
of~\cite[Lemma~4]{RT} is the same for both groups. Lemma~4 of~\cite{RT} holds in any representation with the same proof.

Consider a set $\mathcal P$ of pairs $(z,v)$ with $v\in W_{\Z,z}$ Hodge at $z$ and the two properties
\begin{enumerate}
\item[(P1)] $z$ is isolated in the Hodge locus of $v$;
\item[(P2)] $m<c(v)$ for every $Y$ and $B$ as above.
\end{enumerate}

\begin{proposition}[{\cite[\S3]{RT}}]\label{pr:engine}
For every $\varepsilon>0$, $\#\{z:\exists(z,v)\in\mathcal P,\ q(v)\le X\}\ll_{V,\varepsilon}X^\varepsilon$.
\end{proposition}
\begin{proof}
This is the proof of~\cite[Theorem~1]{RT} applied to $W$, which uses only these properties of the counted inputs. Lemma~7 of~\cite{RT} bounds the coordinates of $v$ polynomially in $q(v)$ on finitely many definable charts. In a chart, (P1) places $v$ in the definable set on which the base point is an isolated solution of $v\in F^0(s)$. Pila's block theorem covers the relevant integral points by $O_\varepsilon(X^\varepsilon)$ blocks from finitely many definable families. At each counted input, Lemma~6 of~\cite{RT} applies by (P1) and (P2) and excludes moving semialgebraic arcs. The isolated-solution map is therefore locally constant on the counted part of each block. O-minimality bounds the number of its values uniformly. As stated at the end of that proof, definability of the set of counted points is never used.
\end{proof}

\begin{proposition}\label{pr:strict}
For $z\in\mathcal R^{\iso}$ with $\dim S>0$, the pair $(z,w_z)$ satisfies \textup{(P1)} and \textup{(P2)}.
\end{proposition}
\begin{proof}
(P1) follows from Lemma~\ref{lem:local}, since $\mathcal R\cap N'=\{z\}$ after shrinking. For (P2) we follow~\cite[Proposition~5]{RT}. The inverse image on $B$ of the smooth flag locus $T=\{F:w_z\in F^0\}$ of~\cite[Lemma~4]{RT} is isolated at $z$, so $m\le c$ by the dimension theorem. Suppose $m=c$ and let $f$ be $c$ local equations of $T$ with independent differentials. As in~\cite[Proposition~5]{RT}, the projection of the incidence germ
\[
 \{(s,u)\in B\times H(\C):f(u^{-1}F(s))=0\}\quad\text{at }(z,1)
\]
to $H(\C)$ is finite and its image contains a neighborhood of $1$. The real orbit $H(\R)^\circ F_0$ is open in the compact dual~\cite[\S2]{RT}, and $T$ has positive codimension $c=m>0$. Hence the set of $u\in H(\R)$ near $1$ with $f(u^{-1}F_0)\ne0$ is open and nonempty. Since $H$ is connected, $H(\Q)$ is dense in $H(\R)$~\cite[Theorem~25.70]{Milne}, so we may take $u=g\in H(\Q)\cap\mathcal U$ arbitrarily close to $1$. The finite projection then gives $s\in B$ arbitrarily close to $z$ with $gw_z=ge\wedge gf$ Hodge at $s$. Moreover $s\ne z$, because $f(g^{-1}F_0)\ne0$ means that $gw_z$ is not Hodge at $z$. By Lemma~\ref{lem:local}, $s\in\mathcal R$, contradicting $z\in\mathcal R^{\iso}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:iso}]
If $\dim S=0$ there is at most one point. Otherwise apply Proposition~\ref{pr:engine} to $\mathcal P=\{(z,w_z):z\in\mathcal R^{\iso}\}$, which is admissible by Proposition~\ref{pr:strict}. Since $q(w_z)=d(z)^2$ by Lemma~\ref{lem:plucker}, the count up to $X$ is $\ll_{V,\varepsilon}X^{2\varepsilon}$. Replace $\varepsilon$ by $\varepsilon/2$.
\end{proof}

\section{Proof of Theorem~\ref{th:L3}}\label{sec:L3}
Let $z\in\mathcal R\setminus E$. By Lemma~\ref{lem:local} and $\mathcal R\ne S$, the class $w_z$ is new, and $\dim S>0$.

\emph{(P1).} By Cattani, Deligne and Kaplan~\cite[Theorem~1.1 and Corollaries~1.2--1.3]{CDK} the Hodge locus of the flat translates of $w_z$ is algebraic. Let $Y$ be a component through $z$ and suppose $\dim Y>0$. On a branch on which the class continues, the generic Mumford--Tate group fixes its weight-zero twist. Thus the class remains Hodge on the special closure of that branch. Here one takes a component of the incidence space through the specified lift before projecting to $S$, to keep track of the class. This closure is positive-dimensional and contains $z$. It is strict because $w_z$ is new. This contradicts $z\notin E$.

\emph{(P2).} This is~\cite[Proposition~8]{RT} applied to $v=w_z$. That proof uses that $v$ is Hodge, new and isolated for its own condition, that every positive-dimensional $Y$ through $z$ has the generic Mumford--Tate group of $S$, and (L3). The assertion about the generic group holds because otherwise the special closure of $Y$ would be a positive-dimensional strict special subvariety through $z$. In outline, $c_1=\dim\mathfrak h^{-1}w_z$ equations already isolate $z$ on every branch by horizontality, so $m\le c_1$. If $c=c_1$, every grade of absolute value at least two in $\mathfrak h$ kills $w_z$. By~\cite[Propositions~7.4--7.5]{BKU} and (L3), the stabilizer of $w_z$ would then contain every rational simple factor of $\mathfrak h$ (apply the argument to one real summand of level at least three in each rational factor, then use rationality). This gives $c=0$, impossible for $m>0$. Hence $m\le c_1<c$.

Proposition~\ref{pr:engine} now applies to $\mathcal P=\{(z,w_z):z\in\mathcal R\setminus E\}$, and Lemma~\ref{lem:plucker}(a) converts the bound. \qed

\begin{remark}
In Corollary~\ref{cor:curve} the stabilizer of $w_z$ in $\Sp(V)$ is $\Sp(U)\times\Sp(U^\perp)$ for $U=\Gamma_z\otimes\Q$. With this stabilizer one could also try to apply Urbanik's theorem~\cite[Theorem~1.10]{Urbanik}, as~\cite[\S4]{RT} does in the orthogonal case. We have not checked his equality hypothesis between this stabilizer and the generic group of the subdomain. The proof above does not depend on it.
\end{remark}

\section{The symmetric cube over \texorpdfstring{$Y(3)$}{Y(3)}}\label{sec:sym3}
Let $e_1,e_2$ be a symplectic basis of $H^1(E_\tau,\Z)$ with $Q(e_1,e_2)=1$ in a marking where $H^{1,0}=\C(e_1+\tau e_2)$ and $\tau$ lies in the upper half-plane. The group $\Gamma(3)$ is torsion free, so $Y(3)$ is a smooth affine curve carrying the universal curve. Use the monomial lattice $e_1^ae_2^b$, $a+b=3$, in $\Sym^3H^1(E,\Z)$. Sum over all six permutations of each monomial in $H^1(E_\tau,\Z)^{\otimes3}$ and divide $Q^{\otimes3}$ by $12$. This gives an integral $\SL_2(\Z)$-invariant alternating form with
\[
 Q_3(e_1^3,e_2^3)=3,\qquad Q_3(e_1^2e_2,e_1e_2^2)=-1,
\]
and all other pairings of monomials zero. Up to sign it polarizes $V$. The Hodge line $V^{3,0}$ is spanned by $\omega^3$, where $\omega=e_1+\tau e_2$, so in monomial coordinates $\omega^3=(1,3\tau,3\tau^2,\tau^3)$. The monodromy is Zariski dense in $\SL_2$ acting by $\Sym^3$, as in~\cite[\S7]{RT}. Its Lie algebra has Hodge grades $0,\pm1$ only, so (L3) fails.

\begin{proof}[Proof of Proposition~\ref{pr:sym3}]
\emph{Rank two forces CM.} If $L$ is rational, so is the line spanned by $\omega^3\wedge\bar\omega^3$. Its Pl\"ucker coordinates $p_{ij}$ satisfy $p_{01}=3(\bar\tau-\tau)\ne0$, $p_{02}=3(\bar\tau^2-\tau^2)$ and $p_{12}=9\tau\bar\tau(\bar\tau-\tau)$. Hence $\tau+\bar\tau$ and $\tau\bar\tau$ are rational, and $\tau$ is imaginary quadratic.

\emph{CM gives rank two.} Let $a\tau^2+b\tau+c=0$ with $a>0$, $\gcd(a,b,c)=1$ and $D=b^2-4ac<0$, so that $D$ is the discriminant of $\End(E_\tau)$. Reducing $\tau^2$ and $\tau^3$ gives $a^2\omega^3=A+\tau B$ with
\[
 A=(a^2,0,-3ac,bc),\qquad B=(0,3a^2,-3ab,b^2-ac).
\]
Hence $L=\C A\oplus\C B$ is rational.

\emph{The discriminant.} The Pl\"ucker coordinates of $A\wedge B$ in the order $01,02,03,12,13,23$ are
\[
 a^2\,(3a^2,\,-3ab,\,b^2-ac,\,9ac,\,-3bc,\,3c^2),
\]
and $Q_3(A,B)=3a^2(b^2-ac)-9a^3c=3a^2D$. A prime $p\ne3$ dividing the six entries in parentheses would divide $a$, $c$ and then $b$. If $9$ divided all six entries, then $3$ would divide $a$ and $c$, and then $b$ because $3\mid b^2-ac$, contrary to primitivity. So their gcd is $\gcd(3,b^2-ac)=\gcd(3,D)$. The index of $\Z A+\Z B$ in its saturation $\Gamma_\tau$ is the content of $A\wedge B$, namely $a^2\gcd(3,D)$. Therefore
\[
 d(\tau)=\frac{|Q_3(A,B)|}{a^2\gcd(3,D)}=\frac{3|D|}{\gcd(3,D)} .
\]
Since $\SL_2(\Z)$ preserves the lattice and $Q_3$, $d$ depends only on the image of $\tau$ in $Y(1)$.

\emph{Counting.} Each point of $Y(1)$ has between one and twelve preimages in $Y(3)$. For an upper bound, CM points of $Y(1)$ correspond to reduced primitive forms, with $|b|\le a\le c$, $a\le\sqrt{|D|/3}$ and $c\le(|D|+a^2)/(4a)$. There are $\ll Y^{3/2}$ of them with $|D|\le Y$, and $|D|\le d$. For a lower bound take integers $T\le a\le2T$, $1\le b\le T/4$ and $3T\le c\le4T$ with $\gcd(a,b)=1$. There are $\gg T^3$ such triples. They are strictly reduced and so give distinct points, with $d\le3|D|\le96T^2$. Hence $\#\{d\le X\}\asymp X^{3/2}$.

The CM points are dense in $Y(3)$, so no point of $\mathcal R$ is isolated in $\mathcal R$. Finally $E=\emptyset$ because the base is a curve.
\end{proof}

\section{Finiteness, Galois orbits and what remains}\label{sec:finite}
For an integer-valued invariant, finiteness of $\mathcal R\setminus E$ is the statement that $\#\{d\le X\}$ is eventually constant. Theorems~\ref{th:iso} and~\ref{th:L3} give the bound for every power. They give no finiteness, as for counting results of Pila--Wilkie type in general. The standard Pila--Zannier argument turns them into finiteness once Galois orbits are large.

\begin{corollary}[Finiteness from Galois orbits]\label{cor:galois}
Suppose $S$ and $V$ come from a smooth projective family over a number field $K$, and that \textup{(L3)} holds with $\mathcal R\ne S$. Suppose there are $A,\delta>0$ such that all but finitely many $z\in\mathcal R\setminus E$ are algebraic and have at least $d(z)^\delta$ conjugates over $K$ lying in $\mathcal R\setminus E$ with discriminant at most $d(z)^A$. Then $\mathcal R\setminus E$ is finite. The same holds with $\mathcal R^{\iso}$ in place of $\mathcal R\setminus E$ and without \textup{(L3)}.
\end{corollary}
\begin{proof}
If not, take such $z$ with $d(z)$ arbitrarily large. Theorem~\ref{th:L3} with $\varepsilon<\delta/A$ bounds the number of points with discriminant at most $d(z)^A$ by $O(d(z)^{A\varepsilon})$, fewer than $d(z)^\delta$ for large $d(z)$.
\end{proof}

In this argument the survival of the rank-two condition, control of the conjugate discriminants and growth of the orbit are separate requirements. For the geometric setting and absolute Hodge hypotheses of~\cite[Theorem~1 and Corollary~5]{Descent}, conjugation preserves $d$ exactly and the polynomial lower bound for orbit sizes is equivalent to finiteness. The least discriminant of a single charge can change~\cite{LongII}. The proof below requires no transport of the charge projector between conjugate fibers.

\paragraph{Other counts.}
Our discriminant is the covolume of the charge lattice. It bounds the shortest charge by Lemma~\ref{lem:plucker}(c), but a short charge does not bound $d$: a long thin lattice has a short vector and large covolume. Counting rank-two points by the entropy of their \emph{shortest} charge, or counting pairs $(z,\gamma)$ by $Q(C\gamma,\gamma)$ alone, would require controlling such lattices. A single rational charge gives no Hodge class in $\bigwedge^2V$, so the present method does not apply directly. For each fixed discriminant, finiteness of the points of $\mathcal R^{\iso}$, and under \textup{(L3)} of $\mathcal R\setminus E$, follows already from~\cite[Theorem~1.1]{BGST} applied to $W$, since these points are isolated in the Hodge locus of their class. Our bound makes it uniform. We make no claim about microscopic states or stability of the charges.

\paragraph{Computations.}
The pairing and content identities of Section~\ref{sec:sym3} were checked exactly on 19,432 primitive triples with $|b|\le a\le c<45$, $1\le a\le30$, with a saturation check for $a\le6$, $c\le12$. The accompanying scripts also test the denominator formula, the trace-zero line and the symplectic evaluation in Section~\ref{sec:bounds}. These calculations do not verify period comparison.

\section{Two conditional bounds in rank four}\label{sec:bounds}

Let $S$ now be a smooth irreducible curve over $\overline{\Q}$ with a fixed locally closed embedding into projective space over that field. Consider a smooth projective family over $S$ of Calabi--Yau threefolds with trivial canonical bundle, $h^{1,0}=0$ and $h^{2,1}=1$. Use the full middle cohomology modulo torsion. Its alternating form is unimodular by Poincar\'e duality and the cohomology is primitive by hard Lefschetz. Write $h$ for absolute logarithmic height and, at an algebraic parameter, put
\[
 B(t)=\max\{2,[\Q(t):\Q],h(t)\}.
\]
The field here is generated by the projective coordinate ratios.

\begin{theorem}[Conditional estimates]\label{th:pair}
Assume the indicated parts of the finite-precision comparison theorem~\cite[Theorem~7.6]{OAI} for the system specified below.
\begin{enumerate}
\item Under part \textup{(i)}, $d(t)\ll B(t)^a$ at all algebraic rank-two parameters, for some $a>0$.
\item Under part \textup{(ii)}, if $H_S=\Sp_4$, every rank-two parameter is algebraic and $B(t)\ll(1+\log d(t))^b$ for some $b>0$.
\end{enumerate}
In particular, with both inputs and full monodromy, the complex rank-two locus is finite. All constants may depend on the fixed family and embedding.
\end{theorem}

The full-monodromy conclusion already appears conditionally in~\cite[Theorem~4(1), Corollary~8]{LongI}. We use that paper's change of scale and vertical tangent argument. Here we separate the two inequalities, recover the projector by a trace calculation and handle a transcendental point by choosing approximation scales on the curve itself. Part (ii) uses part (i) internally in~\cite[\S16]{OAI}. The separation concerns the conclusions used, not independence of their proofs.

For comparison, the stronger assertion of Goel~\cite[Theorem~1.1(1)]{Goel} would give finiteness directly. A proper extreme projector cannot be generic under full monodromy. The strict Hodge locus would be algebraic at level three, hence finite on the curve since it is a countable union of proper special subvarieties. See also He and Jian~\cite[Theorems~1.1--1.2]{HJ} for geometric mixed variations. We assume neither of those conclusions. We do not verify the external comparison theorem here.

\subsection{The system and the meaning of the bounds}
The operative result is the comparison statement on pp.~33--34 of~\cite{OAI}. Its scope includes path-geometric systems. To check~\cite[Definition~6.7]{OAI}, shrink the curve and choose a smooth relative hyperplane section $D$ by Bertini on the generic fiber. On a fiber $X$, weak Lefschetz gives $H^1(D)=H^1(X)=0$, so the Gysin sequence injects $H^3(X)$ into $H^3(X\setminus D)$. Restriction is compatible in Betti, algebraic de Rham and dyadic \'etale realizations. The affine complement has relative dimension three and a smooth compactification with smooth relative boundary. Thus it supplies a generator with unit coefficients. Smooth projective cohomology supplies the integral variation, regular singular filtered connection and lisse realization after spreading out.

Include a separate Tate line. Pass to a connected finite \'etale cover trivializing the lattice modulo four and enlarge the number field for the data, the dyadic lattice and $i=\sqrt{-1}$. The residual arithmetic action factors through the ground field, so a fixed further extension kills it. This is the level convention of~\cite[\S\S6,15]{OAI}. The connected monodromy is unchanged. Fix the finite sector charts, lattice markings and algebraic frames of the logarithmic extension there. Use closed affine charts with the required inverses and a regular generator of the top filtered line, shrinking and subdividing as needed.

For a lift $x$ of $t$, the degree and logarithmic height in these charts are $O(B(t))$. Indeed the finite cover bounds the relative degree over a fixed field, and on smooth projective completions the pullback of an ample divisor is ample. Each fixed rational coordinate function has height bounded by a constant times that ample height plus a constant. The same bounds in the reverse direction follow from the map to $S$. We can restore the finitely many omitted algebraic parameters at the end.

Use the ordinary ultrapower of~\cite[\S7.1]{OAI} along a nonprincipal ultrafilter on a sequence in one chart. For an infinite positive scale $u$, a subpower bound $u^{o(1)}$ means a bound by every standard positive power of $u$. Low algebraic lists have subpower length, polynomial degrees, degree of a common coefficient field and absolute \emph{logarithmic} heights. Fix precision $g=10$. A number is moderate if $\log^+|z|\le u^{g+o(1)}$, and negligible if zero or its inverse is not moderate. Residues identify moderate tuples differing by negligible amounts. A tuple has gap if every low polynomial with negligible value there vanishes there.

We use~\cite[Lemmas~7.2, 7.3 and 7.5]{OAI}. A gap representative has as its smallest low closed locus the residue low locus, which is irreducible. Coordinate projections to the corresponding residue loci are dominant. A proper residue locus on our curve therefore yields a negligibly close point with low field degree and logarithmic height, by elimination in dimension zero.

\subsection{Small comparison and the charge lattice}
Let $H$ denote the free integral lattice, $W_0$ the rational charge plane, $L=H\cap W_0$ and $P$ the orthogonal projector. In this subsection $W_0$ denotes a plane in $H_\Q$, not a weight filtration. Since $L$ is saturated, $H\to L^*$ given by pairing is onto by unimodularity. Identifying the dual by the alternating form on the plane gives
\[
 P(H)=L^\vee=d^{-1}L,\qquad nP(H)\subset L\ \Longleftrightarrow\ d\mid n.
\]
Every Hodge endomorphism preserves the extreme and middle planes by type. On a symplectic plane the equation $A^t Q=QA$ forces $A$ to be scalar. Hence the self-adjoint trace-zero Hodge endomorphisms form precisely $\Q(2P-I)$, including in the presence of complex multiplication.

If the first estimate fails, choose algebraic rank-two points with $d>B^j$ at step $j$ and take $u=d$. The lifted singleton is low. Apply~\cite[Theorem~7.6(i)]{OAI} to $V^{\otimes2}(3)$, identified by the polarization with $\End(V)$. The generic Hodge vectors of this singleton are exactly its Hodge endomorphisms. Their basis has subpower \emph{absolute numerators and denominators}. Solving the trace and adjoint equations by bounded-size minors and clearing a bounded number of denominators gives a nonzero integral $A=k(2P-I)$ with subpower entries. Its rational eigenvalue $k$ is integral and $|k|\le4\max |A_{ij}|$. Now $A+kI=2kP$ is integral, so $d\mid 2k$, impossible at scale $d$. The least positive multiplier for $2P-I$ is exactly $d/\gcd(d,2)$.

\subsection{A rank obstruction on the residue locus}
Here and below assume full monodromy and part (ii). Let $p=(x,c(x))$ be a moderate point of the comparison graph, including Tate and inverse slots, with residue base locus the full curve. Suppose the marked extreme plane has low equations at this scale. We show these conditions are incompatible.

Write $Y$ for the residue low locus of $p$. Take a gap representative $q=(y,\sigma)$ in the continued marking as in~\cite[Theorem~7.6(ii)]{OAI}. The frame maps Betti to de Rham coordinates. Denote its middle block also by $\sigma$. For a top generator $\omega$ the incidence
\[
 \sigma^{-1}\omega(y)\in W_{0,\C}
\]
holds on $Y$ near $q$, keeping the marked plane fixed. Indeed the equations with variable frame and base are low after clearing fixed chart denominators. They vanish at $p$, hence are negligible at $q$, vanish there by gap and hold on its exact low locus. The chart denominators remain units because their inverses were included. This argument does not presume gap for $p$.

Put $v=\sigma^{-1}\omega(y)\ne0$ and $\Omega=\sigma^{-1}\nabla\sigma$ at $q$. For any tangent vector $\xi$ of $Y$ vertical over the base, differentiating incidence gives $-\Omega(\xi)v\in W_{0,\C}$, since the connection term in the base direction vanishes. Consequently
\[
 T_qY\longrightarrow V_\C/W_{0,\C},\qquad
 \xi\longmapsto\Omega(\xi)v\bmod W_{0,\C}
\]
has rank at most one. These are tangent vectors of the algebraic locus $Y$. By~\cite[(7.3)]{OAI} the discrepancy form before projection fills the Lie algebra of the generic Mumford--Tate group on the residue base. Its middle projection contains $\mathfrak{sp}_4$ by the connected monodromy theorem~\cite[Theorems~6.19 and 6.24]{SM}. Now $\mathfrak{sp}_4 v=V_\C$. Indeed for any $w$ take $b=Qw$ in matrix notation and $r^tv=1$. Then $Q^{-1}(br^t+rb^t-(b^tv)rr^t)$ is symplectic infinitesimally and sends $v$ to $w$. The displayed map has rank two, a contradiction.

\subsection{Choosing the scale}
Suppose the second estimate fails at algebraic points. Choose $B>(2+\log d)^j$ and put $u=B$. For every low polynomial $f$, both the degree and logarithmic height of $f(x)$ are at most $u^{1+o(1)}$ by the compositum bound and polynomial evaluation. For nonzero values the product formula gives $|\log|f(x)||\le u^{2+o(1)}$. Thus $x$ has gap. Its residue locus cannot be a point, since then $x$ and its image would be low, contrary to $u=B$. Formula~(6.1) of~\cite{OAI} gives moderation of the graph tuple. The regularized comparison and its inverse are bounded in the smaller sectors, and the nilpotent exponentials are polynomials in boundary logarithms of size $O(1+u^2)$, using bounded arguments and the product formula for the fixed boundary coordinates.

By Schmid's one-variable estimate~\cite[Theorems~(6.6) and (6.6$'$)]{Schmid}, the Hodge norms of a flat basis and its dual grow at most polynomially in these logarithms. In the interior use compactness. Since $P$ is orthogonal for the positive Hodge metric, $|P_{ij}|\le\|e_i^*\|\|e_j\|\ll u^{O(1)}$. Thus $dP-dI$ has integral entries of logarithmic height $O(1+\log d+\log u)=u^{o(1)}$. Its kernel gives the required low equations, contradicting the rank obstruction.

For a fixed transcendental parameter, the fixed rational plane is low and the graph point moderate at every infinite scale. Choose a transcendental affine coordinate $z$ upstairs. Let $r_n$ be its least distance to an algebraic number of degree and logarithmic height both at most $n$. Northcott gives a positive minimum, tending to zero by density of the Gaussian rationals. At each strict drop $r_{n+1}<r_n$ the two minimizers are distinct. Their difference has degree at most $(n+1)^2$ and height at most $2(n+1)+\log 2$. Hence
\[
 2r_n\ge\exp\bigl(-(n+1)^2(2(n+1)+\log 2)\bigr).
\]
Take $u$ along the infinitely many such $n$. A low algebraic approximation would satisfy both bounds $n$ and could not be negligibly close. The residue base is again the whole curve, giving the same contradiction.

Finally $d\ll(1+\log d)^{ab}$ bounds $d$, then $B$ is bounded and Northcott concludes the proof of Theorem~\ref{th:pair}. For the mirror quintic use the resolved quotient of the Dwork pencil~\cite[\S1]{BVK}, after finite base change and shrinking if needed to spread a projective crepant resolution of the geometric generic fiber. The Hodge numbers in degree three are $(1,1,1,1)$ and the monodromy is as in Corollary~\ref{cor:curve}. Finiteness descends through the finite parameter map. This gives no numerical bound or list.

\section{A separate uniformity statement}
\begin{corollary}[Conditional on {\cite[Theorem~4.2]{IX}}]
Fix a number field, a finite set of finite places, an odd dimension and a bound for the middle Betti number. Among smooth projective geometrically integral varieties over that field with $h^{n,0}=1$ in the given dimension $n$, impose condition \textup{(R)} of~\cite{IX} outside the chosen set. At rank two the integral charge lattices with Hodge structure and pairing have finitely many isometry classes across all such varieties and embeddings. Every $d$ divides one common positive integer.
\end{corollary}
\begin{proof}
Condition (R) allows, at each indicated place, birational equivalence after finite unramified local extension to a smooth projective variety with good reduction. The least rational Hodge substructure containing the top line contains its conjugate and hence equals the rational extreme plane at rank two. Apply~\cite[Theorem~4.2]{IX} to this summand and its saturated lattice. The dual-lattice calculation above uses only unimodularity of free middle cohomology and the alternating pairing on the plane, so its exact denominator divides the common denominator there.
\end{proof}
On a full-monodromy threefold curve even fixed-discriminant finiteness now suffices for the restricted count. For bounded families with infinitesimal Torelli, \cite[Theorem~5.3]{IX} already gives finiteness of geometric isomorphism classes under (R). Neither statement controls varying fields and places in Theorem~\ref{th:pair}.

\end{document}